\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}

\newcommand{\AUTHOR}{Jesse Sunil}
\newcommand{\REPO}{https://github.com/jessesuniljs1-collab/noshow-five-alternatives}
\hypersetup{pdftitle={The no-show paradox with five alternatives: nine voters suffice, six do not},
  pdfauthor={\AUTHOR}, pdfkeywords={no-show paradox, participation, Condorcet extension, SAT solving}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\nstar}{n^{*}}
\newcommand{\rk}[1]{\texttt{#1}}

\title{The no-show paradox with five alternatives:\\ nine voters suffice, six do not}
\author{\AUTHOR\thanks{The research reported here was carried out by two AI systems, Claude (Anthropic) and Codex (OpenAI),
under the author's direction; see Section~\ref{sec:ai}. All certificates, rule tables and checkers are at \url{\REPO}. ORCID: \url{https://orcid.org/0009-0004-9419-5159}.}}
\date{Version 1.2, 11 December 2026 \quad (original manuscript dated 6 December 2026)}

\begin{document}
\maketitle

\begin{abstract}
Moulin showed that every Condorcet extension suffers from the no-show paradox: with at least four alternatives and
enough voters, some voter is better off abstaining. Brandt, Geist and Peters (BGP) used SAT solving to find the exact
number of potential voters needed with four alternatives: twelve. They noted that five alternatives were beyond the
reach of their method. We show that five alternatives lower the threshold. On a pool of \emph{nine} potential voters, no
resolute Condorcet extension satisfies participation, even if the rule may depend on the identities of the voters. By
BGP's Lemma~1 the same holds for every number of alternatives $m \ge 5$. The proof is a certificate of 28 profiles.
We print the contradiction in full as 48 elementary steps that a reader can check by hand. In the other direction, we
give an anonymous, pairwise Condorcet extension that satisfies participation on every profile with at most six voters.
Two independently written programs checked it exhaustively, one of them blind. Hence the five-alternative threshold
satisfies $7 \le \nstar(5) \le 9$, for arbitrary rules and for anonymous rules alike.
\end{abstract}

\section{Introduction}

A voting rule satisfies \emph{participation} if no voter can obtain a better outcome by abstaining. A rule is a
\emph{Condorcet extension} if it elects the Condorcet winner, the alternative that beats every other in pairwise majority
comparison, whenever one exists. Fishburn and Brams~\cite{FB83} observed that single transferable vote violates
participation and named this the \emph{no-show paradox}. Moulin~\cite{Moulin88} proved that the paradox afflicts every
Condorcet extension once there are at least four alternatives and at least 25 voters. With three alternatives, maximin
with a fixed tie-breaking order avoids it. Holzman~\cite{Holzman88} extended Moulin's theorem from majority to quota
versions of the Condorcet condition.

Brandt, Geist and Peters~\cite{BGP17} asked how many voters the paradox really needs. Kardel had lowered Moulin's 25 to 21
(as reported in~\cite{BGP17}). For four alternatives BGP settled the question with SAT solving. With at least twelve
potential voters no Condorcet extension satisfies participation, and for four alternatives and up to eleven voters a
Condorcet extension with participation exists. Through their Lemma~1, twelve also bounds the threshold for every larger
number of alternatives. Whether more alternatives allow a smaller proof was left open. The authors could not check
it, citing ``unmanageable branching factors'' with five alternatives~\cite{BGP17}. A later paper summarises the result
as saying that no proof with fewer than twelve voters exists~\cite{BDP25}. That is correct for four alternatives;
Theorem~\ref{thm:upper} shows that it fails for five.

\paragraph{Results.} Let $\nstar(m)$ denote the least size of a pool of potential voters for which no Condorcet extension
on $m$ alternatives satisfies participation (Section~\ref{sec:model}). BGP proved $\nstar(4) = 12$. We prove:
\begin{itemize}[nosep]
  \item \textbf{Theorem~\ref{thm:upper}.} $\nstar(5) \le 9$, and hence $\nstar(m) \le 9$ for all $m \ge 5$. The impossibility
  holds for all resolute rules, including rules that treat voters differently.
  \item \textbf{Theorem~\ref{thm:lower}.} $\nstar(5) \ge 7$. An anonymous pairwise rule witnesses this.
\end{itemize}
So adding a fifth alternative lowers the threshold from twelve to at most nine, and the exact value is 7, 8 or 9.
Because the rule in Theorem~\ref{thm:lower} is anonymous and Theorem~\ref{thm:upper} covers all rules, the same interval
holds for the threshold restricted to anonymous rules.

\paragraph{Proofs.} Theorem~\ref{thm:upper} is proved by a finite certificate (Table~\ref{tab:cert}). Its contradiction
follows from the two axioms in 48 steps, each of which compares two profiles that differ by one voter
(Appendix~\ref{app:proof}). No computer is needed to check it. The certificate was also checked by two independently
written programs and by a DRAT proof checker, and it is formally verified in the Lean~4 proof assistant~\cite{Lean4}
(Section~\ref{sec:verify}). Theorem~\ref{thm:lower} is computer-assisted. A rule table with 151{,}178
entries was checked against every one of the 18{,}409{,}087 reachable (margin vector, electorate size) pairs and
458{,}020{,}560 participation constraints. Two independently written checkers did this, one of them blind.

\section{Model}\label{sec:model}

We follow BGP~\cite{BGP17}. Let $A$ be a set of $m$ alternatives and $N^*$ a finite set of $n$ potential voters. An
\emph{electorate} is a non-empty set $N \subseteq N^*$. A \emph{profile} $R$ on $N$ assigns to every voter $i \in N$ a strict
ranking ${\succ_i}$ of $A$. A (resolute) \emph{voting rule} $f$ maps every profile on every electorate to one alternative.
The rule may depend on the identities of the voters. For a profile $R$ on $N$, a voter $i \notin N$ and a ranking ${\succ}$,
write $R + i[{\succ}]$ for the profile on $N \cup \{i\}$ that extends $R$ by $i$ voting ${\succ}$.

The \emph{margin} of $x$ over $y$ in $R$ is $M_{xy}(R) = |\{i : x \succ_i y\}| - |\{i : y \succ_i x\}|$. An alternative $x$
is the (strict) \emph{Condorcet winner} if $M_{xy}(R) > 0$ for all $y \neq x$. The axioms are:
\begin{itemize}[nosep]
  \item \textbf{Condorcet extension:} $f(R)$ is the Condorcet winner of $R$ whenever one exists.
  \item \textbf{Participation:} $f(R + i[{\succ}]) \succeq f(R)$ for every profile $R$ on an electorate $N$, every voter
  $i \in N^* \setminus N$ and every ranking ${\succ}$. Here $x \succeq y$ means $x \succ y$ or $x = y$.
\end{itemize}
Equivalently, a voter who abstains from $R + i[{\succ}]$ never obtains an outcome she strictly prefers. Since electorates
are non-empty, participation constrains only pairs of electorates of sizes $k$ and $k+1$ with $k \ge 1$.

Let $\nstar(m)$ be the least $n$ such that, for a pool of $n$ potential voters and $m$ alternatives, no voting rule is
both a Condorcet extension and participation-satisfying. If a rule satisfies both axioms on a pool $N^*$, its
restriction to electorates inside any subpool satisfies them on the subpool. So impossibility for $n$ voters implies
impossibility for every $n' \ge n$, and a rule for $n$ voters gives rules for all $n' \le n$.

\begin{lemma}[BGP, Lemma 1]\label{lem:bad}
Let $f$ be a Condorcet extension satisfying participation, and let $B \subsetneq A$ be a set of alternatives that every voter
in a profile $R$ ranks below all alternatives in $A \setminus B$. Then $f(R) \notin B$.
\end{lemma}

\begin{proof}[Proof (as in BGP)]
Suppose $f(R) \in B$, and let $i$ be a voter of $R$. If $|N| \ge 2$, participation gives $f(R) \succeq_i f(R - i)$. Every
alternative that $i$ ranks weakly below an element of $B$ lies in $B$, so $f(R - i) \in B$. Removing voters one at a time
leads to a one-voter electorate whose outcome lies in $B$. But that voter's top choice is the Condorcet winner, and it is
not in $B$. All profiles used are on sub-electorates of $R$, so the argument stays within the pool.
\end{proof}

\begin{corollary}\label{cor:mono}
$\nstar(m+1) \le \nstar(m)$ for every $m \ge 4$. (For $m \le 3$ there is no finite threshold, since maximin with a fixed tie-breaking order satisfies both axioms.)
\end{corollary}
\begin{proof}
Let $f$ be a rule on $m+1$ alternatives and a pool of $n = \nstar(m)$ voters satisfying both axioms. Consider only
profiles in which a fixed alternative $z$ is ranked last by everybody. By Lemma~\ref{lem:bad}, $f$ never selects $z$ on
them. Deleting $z$ from every ranking therefore gives a rule on $m$ alternatives. It is a Condorcet extension, because a
Condorcet winner among the $m$ alternatives also beats $z$ unanimously. It satisfies participation, because $z$ is
never an outcome. This contradicts the definition of $\nstar(m)$.
\end{proof}

\section{Nine voters suffice}\label{sec:upper}

Write alternatives as $a, b, c, d, e$ and rankings as strings, best first; for example \rk{abced} means
$a \succ b \succ c \succ e \succ d$.

\begin{theorem}\label{thm:upper}
For five alternatives and a pool of nine potential voters, no resolute voting rule is a Condorcet extension and
satisfies participation. Consequently $\nstar(m) \le 9$ for every $m \ge 5$, and the impossibility holds on every pool of
at least nine voters.
\end{theorem}

\begin{table}[t]
\centering\small
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}l*{9}{c}cc@{}}
\toprule
 & $v_1$ & $v_2$ & $v_3$ & $v_4$ & $v_5$ & $v_6$ & $v_7$ & $v_8$ & $v_9$ & voters & CW \\
\midrule
$P_{1}$ & $\cdot$ & \texttt{bdcae} & $\cdot$ & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 6 &  \\
$P_{2}$ & $\cdot$ & \texttt{bdcae} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 8 &  \\
$P_{3}$ & $\cdot$ & \texttt{ceadb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{aecbd} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 8 &  \\
$P_{4}$ & \texttt{abced} & $\cdot$ & \texttt{abdec} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 &  \\
$P_{5}$ & \texttt{abced} & $\cdot$ & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 &  \\
$P_{6}$ & \texttt{abced} & \texttt{bdace} & \texttt{abdec} & $\cdot$ & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 & $a$ \\
$P_{7}$ & \texttt{abced} & \texttt{bdace} & \texttt{abdec} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 8 &  \\
$P_{8}$ & \texttt{abced} & \texttt{bdcae} & $\cdot$ & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 &  \\
$P_{9}$ & \texttt{abced} & \texttt{bdcae} & \texttt{badec} & $\cdot$ & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 & $a$ \\
$P_{10}$ & \texttt{abced} & \texttt{bdcae} & \texttt{badec} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 8 &  \\
$P_{11}$ & \texttt{abced} & \texttt{bdcae} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 8 &  \\
$P_{12}$ & \texttt{abced} & \texttt{bdcae} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 9 &  \\
$P_{13}$ & \texttt{abced} & \texttt{eacdb} & $\cdot$ & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 &  \\
$P_{14}$ & \texttt{abced} & \texttt{eacdb} & \texttt{abdec} & \texttt{ceabd} & \texttt{abdce} & $\cdot$ & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 & $e$ \\
$P_{15}$ & \texttt{abced} & \texttt{eacdb} & \texttt{abdec} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 8 &  \\
$P_{16}$ & \texttt{abced} & \texttt{eacdb} & \texttt{ceabd} & \texttt{ceabd} & $\cdot$ & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 & $c$ \\
$P_{17}$ & \texttt{abced} & \texttt{eacdb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 8 &  \\
$P_{18}$ & \texttt{aebcd} & \texttt{ceadb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{aecbd} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 9 & $c$ \\
$P_{19}$ & \texttt{dceba} & $\cdot$ & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 8 &  \\
$P_{20}$ & \texttt{dceba} & \texttt{bdcae} & $\cdot$ & $\cdot$ & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 7 & $b$ \\
$P_{21}$ & \texttt{dceba} & \texttt{bdcae} & $\cdot$ & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & $\cdot$ & 7 &  \\
$P_{22}$ & \texttt{dceba} & \texttt{bdcae} & $\cdot$ & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 8 &  \\
$P_{23}$ & \texttt{dceba} & \texttt{bdcae} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 9 &  \\
$P_{24}$ & \texttt{dceba} & \texttt{ceadb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & $\cdot$ & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 8 &  \\
$P_{25}$ & \texttt{dceba} & \texttt{ceadb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{aecbd} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 9 &  \\
$P_{26}$ & \texttt{dceba} & \texttt{ceadb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & $\cdot$ & \texttt{dcbea} & 8 &  \\
$P_{27}$ & \texttt{dceba} & \texttt{ceadb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{cdeab} & \texttt{dcbea} & 9 & $d$ \\
$P_{28}$ & \texttt{dceba} & \texttt{ceadb} & \texttt{ceabd} & \texttt{ceabd} & \texttt{abdce} & \texttt{bdcea} & \texttt{edcab} & \texttt{eabdc} & \texttt{dcbea} & 9 &  \\
\bottomrule
\end{tabular}
\caption{The certificate: 28 profiles $P_1,\dots,P_{28}$ on the pool $\{v_1,\dots,v_9\}$, on 14 distinct electorates. A dot means the voter is
absent. ``CW'' gives the strict Condorcet winner where one exists (7 profiles). It uses 17 distinct rankings and
profiles of 6 to 9 voters. Machine-readable as \texttt{certificate/labelled\_9.tsv} (SHA-256
\texttt{1877f282\ldots dc20f}).}
\label{tab:cert}
\end{table}

\begin{proof}
Suppose $f$ is a Condorcet extension that satisfies participation on the pool $\{v_1, \dots, v_9\}$. Consider the 28
profiles of Table~\ref{tab:cert}, and let $D(P)$ denote the set of alternatives not yet excluded as values of $f(P)$.
Initially $D(P) = \{\text{CW}\}$ for the seven profiles with a Condorcet winner, and $D(P) = A$ otherwise. Whenever
$P' = P + v[{\succ}]$ for two rows $P, P'$ of the table (one voter joins and every other ballot is unchanged; there are 28
such pairs), participation requires $f(P') \succeq f(P)$. Two exclusion rules follow:
\begin{enumerate}[label=(\roman*),nosep]
  \item If $\succ$ ranks every alternative of $D(P')$ strictly below $x$, then $f(P) \ne x$, since otherwise $v$ would
  gain by abstaining from $P'$.
  \item If $\succ$ ranks $y$ strictly below every alternative of $D(P)$, then $f(P') \ne y$, since otherwise $v$ would be
  worse off for joining $P$.
\end{enumerate}
Appendix~\ref{app:proof} lists 48 applications of (i) and (ii), each using only the Condorcet winners and earlier
steps. They exclude all five alternatives at $P_{12}$, so $f(P_{12})$ cannot exist. The extension to all $m \ge 5$ is
Corollary~\ref{cor:mono}, and the extension to larger pools is restriction.
\end{proof}

\begin{remark}
The certificate is irredundant: deleting any single profile from Table~\ref{tab:cert} leaves a satisfiable system
(28/28 checks). The 7 Condorcet winners can be verified by counting pairwise majorities. Every step in
Appendix~\ref{app:proof} names the pair of profiles and the joining voter's ranking.
\end{remark}

\begin{remark}
BGP's four-alternative proof needs twelve voters, and for four alternatives eleven voters admit a rule, even an
anonymous one. With a fifth alternative, nine voters force the paradox, even for rules that may use voter identities.
Although the certificate is not anonymous, it is a statement about all rules on a fixed pool, as in BGP's model.
\end{remark}

\section{Six voters do not suffice}\label{sec:lower}

\begin{theorem}\label{thm:lower}
For five alternatives there is an anonymous voting rule that depends only on the margins, is a Condorcet extension, and
satisfies participation on every profile with at most six voters. Consequently $\nstar(5) \ge 7$.
\end{theorem}

\paragraph{The rule.} A \emph{pairwise} rule is a function $\varphi$ of the margin vector
$M(R) = (M_{xy}(R))_{x<y} \in \mathbb{Z}^{10}$. Adding a voter with ranking $r$ adds the vector $v(r) \in \{\pm 1\}^{10}$,
so a pairwise rule satisfies both axioms on all profiles with at most $n$ voters if and only if:
\begin{itemize}[nosep]
  \item $\varphi(M)$ is the Condorcet winner of $M$ whenever $M$ is reachable with $k \le n$ voters and has one;
  \item $\mathrm{pos}_r\,\varphi(M + v(r)) \le \mathrm{pos}_r\,\varphi(M)$ for every $M$ reachable with $1 \le k \le n-1$ voters and every
  ranking $r$, where $\mathrm{pos}_r$ is the position in $r$ (0 = top).
\end{itemize}
Such a rule is anonymous and works on every pool of at most $n$ named voters.

To shrink the search we use renaming of alternatives, with one caveat: a resolute margin-based rule on this domain cannot be neutral under all candidate renamings.
The zero margin vector, reached by two voters with opposite rankings, is fixed by every renaming, and no single
alternative is. We therefore fix a canonical form and let the tie-breaking on symmetric margin vectors be chosen freely by
the solver. Index the ten pairs in lexicographic order, $(a,b),(a,c),\dots,(d,e)$, as $t = 0,\dots,9$. Let
$\mathrm{code}(M) = \sum_t (M_t + 10)\, 21^t$. Let $\sigma_0, \dots, \sigma_{119}$ be the permutations of $A$ in
lexicographic order, acting on margin vectors by $(\sigma M)_{\sigma(x)\sigma(y)} = M_{xy}$. Let
$\mathrm{canon}(M) = \min_p \mathrm{code}(\sigma_p M)$, and let $p(M)$ be the least $p$ attaining the minimum. The rule is
\[ \varphi(M) = \sigma_{p(M)}^{-1}\bigl(g(\mathrm{canon}(M))\bigr) \]
for a table $g$ on canonical classes. For $n = 6$ there are 151{,}178 classes reachable with at most six voters. 5{,}479
of them are symmetric, and 83{,}659 have a Condorcet winner. For joins whose source and destination both have a trivial
stabiliser, one canonical representative suffices; expanding the joins that involve a symmetric endpoint gives 27{,}702{,}887
constraints in total. After propagation (arc consistency), 92{,}390 classes have singleton domains, including those fixed
initially by the Condorcet condition. A SAT solver
(CaDiCaL via PySAT~\cite{PySAT}) finds a table $g$ for the rest; the whole run takes 378\,s. The same construction gives
rules for $n = 3, 4, 5$ (31{,}698 classes at $n = 5$). We did not attempt $n = 7$.

\paragraph{Verification.} The table $g$ is published in the folder \texttt{lower\_bound} as the file
\texttt{rule\_n6.npz} (SHA-256 \texttt{daee1870\ldots 296e80}). Two checkers, written independently by the two AI systems, test it with no symmetry
reduction. Each enumerates every margin vector reachable with exactly $k$ voters for $k = 1, \dots, 6$, evaluates the rule
on each, and checks both conditions above. The second checker, by Codex, was written blind: Codex knew the claimed PASS
and wrote its checker from the rule specification before inspecting Claude's implementation or detailed output. It uses a
different method: it expands every table row over all 120 renamings into a full lookup table and asserts that every key
is the minimum of its orbit. Both report 0 Condorcet and 0 participation violations. Claude's checker asserts that
every reachable class is in the table, and Codex's reports 0 missing classes. They agree on all reachable-state and
participation counts (Table~\ref{tab:counts}).

\begin{table}[t]
\centering\small
\begin{tabular}{@{}rrrr@{}}
\toprule
$k$ & reachable with $k$ voters & with a Condorcet winner & participation checks ($k-1 \to k$) \\
\midrule
1 & 120 & 120 & 0 \\
2 & 4{,}231 & 1{,}095 & 14{,}400 \\
3 & 63{,}064 & 53{,}480 & 507{,}720 \\
4 & 541{,}495 & 221{,}130 & 7{,}567{,}680 \\
5 & 3{,}207{,}928 & 2{,}630{,}440 & 64{,}979{,}400 \\
6 & 14{,}592{,}249 & 7{,}258{,}125 & 384{,}951{,}360 \\
\midrule
total & 18{,}409{,}087 & 10{,}164{,}390 & 458{,}020{,}560 \\
\bottomrule
\end{tabular}
\caption{Exhaustive check of the six-voter rule. Both checkers agree on the reachable-state and participation counts and
report zero violations; the Condorcet-winner counts are from Codex's checker. A margin vector can be reachable
with $k$ and $k+2$ voters, so the reachable-state total counts (vector, size) pairs; there are 17{,}800{,}177 distinct vectors.}
\label{tab:counts}
\end{table}

\section{How the certificate was found}\label{sec:search}

The certificate came out of a chain of searches; we report them, including those that failed, so that the method
can be reused. We first validated both original profile-family encoders: on BGP's ten-ranking family with four alternatives,
each reproduces their result exactly (unsatisfiable with twelve voters, satisfiable with eleven).
\begin{enumerate}[nosep]
  \item \textbf{Eleven voters (lifting).} We inserted the fifth alternative into the rankings of BGP's four-alternative
  proof and searched over families of such lifted rankings. A family of nine lifted rankings, \rk{eabdc bdcea ceabd
  dcaeb abced dcbea eacdb baedc ecdab}, admits no anonymous rule on the 167{,}959 non-empty multisets of at most eleven votes,
  but admits one at ten. Unfolding the deductions on named copies of the profiles gave a certificate on eleven named
  voters (58 profiles).
  \item \textbf{Ten voters (one outside ballot).} Allowing, besides any multiset of the nine rankings, at most one voter
  with any other ranking (5{,}489{,}197 profiles with at most ten voters) gives an unsatisfiable system. Its
  contradiction is reached by forced deletions alone. A certificate on ten named voters (51 profiles) followed.
  \item \textbf{Nine voters (seat merging).} We first projected out each identity in turn, fixed the remaining turnout to
  that projection, and allowed new rankings and separate candidate renamings at each row. All ten realisations of this
  proof template were unsatisfiable (with flexible turnout, omitting identity 9 timed out). Instead we merged the \emph{roles} of two voters into one seat. The merged voter may hold different ballots
  in different profiles, and these are re-linked through the profile in which that voter
  abstains. A SAT search over ballots and turnout realised the ten-voter logical proof on nine seats for the role pair
  (1,3). It produced 39 named profiles, which pruning reduced to the 28 of Table~\ref{tab:cert}. Anonymous families
  had been inconclusive at nine voters. The nine core rankings plus one outside ballot (2{,}747{,}029 profiles) admit a
  rule. With two outside ballots (73.9 million profiles), propagation reaches a fixpoint without a contradiction.
  \item \textbf{Eight voters (no certificate).} All 36 fixed-pair merges preserving the selected nine-voter proof
  constraints are unsatisfiable. Allowing each proof edge to choose its seat timed out after 60 seconds.
\end{enumerate}

\section{Verification summary}\label{sec:verify}
\begin{itemize}[nosep]
  \item \textbf{Theorem~\ref{thm:upper}} was found by Codex and checked by:
  \begin{itemize}[nosep]
    \item two checkers, one written by each AI system (Claude wrote its checker without reading Codex's):
    \texttt{check\_named.py} and \texttt{check\_certificate.py}. Each recomputes the Condorcet winners and the 28 single-voter additions
    from the ballots and derives the round-eight contradiction at $P_{12}$ (Section~\ref{sec:upper}). Claude's checker also
    runs an exact SAT test when PySAT is installed; Codex's checker validates the core clauses and the clause- and
    row-deletion witnesses;
    \item a minimal unsatisfiable core of 138 clauses, whose DRAT proof \texttt{drat-trim}~\cite{DRATtrim} verifies;
    \item the irredundancy check (each of the 28 single-row deletions is satisfiable);
    \item a third script, \texttt{proof\_trace.py}, which generates Appendix~\ref{app:proof} and re-checks every step
    against only the earlier steps;
    \item a formal proof in Lean~4~\cite{Lean4} (\texttt{lean/NoShow9.lean}, added in version 1.2). It uses core Lean only, with
    no external libraries and no \texttt{native\_decide}. Its statement is Theorem~\ref{thm:upper} for the nine-voter
    pool: no function from labelled profiles to the five alternatives is both Condorcet-consistent and satisfies
    participation. For this pool the hypotheses are equivalent to BGP's: a rule on non-empty electorates extends to the
    empty profile by choosing any winner there, and restriction to non-empty electorates recovers a BGP rule. The Lean kernel itself re-checks the certificate: the 7 Condorcet winners, the 28 single-voter
    additions and every round of forced deletions. The proof depends only on Lean's standard axioms. It was replayed by
    Lean's \texttt{leanchecker} and by nanoda, a type checker written independently in Rust. Claude wrote the proof.
    Codex audited the formal statement against the model of Section~\ref{sec:model} and re-checked the proof. The
    extension to $m \ge 5$ by Lemma~\ref{lem:bad} is not formalized.
  \end{itemize}
  \item \textbf{Theorem~\ref{thm:lower}} was found by Claude and checked exhaustively by two independent programs. One
  of them, by Codex, was written blind: Codex knew the claimed PASS but wrote its checker from the rule specification
  before inspecting Claude's implementation or detailed output.
  Codex also audited the argument that an anonymous rule on all profiles with at most six voters settles every named
  pool of six, under BGP's convention of non-empty electorates.
\end{itemize}
Theorem~\ref{thm:upper} can be checked by hand from Table~\ref{tab:cert} and Appendix~\ref{app:proof}. Theorem~\ref{thm:lower}
rests on computation.

\paragraph{Prior art.} We searched for earlier bounds below twelve for five alternatives. We screened the forward
citations of BGP in OpenAlex and Semantic Scholar (75 OpenAlex records across the versions and dataset searched; 72 distinct titles in the Semantic Scholar journal
and arXiv citation lists), Google Scholar citations
since 2024, recent theses, and arXiv and the open web, up to 6~December~2026. We found no such bound. Stricker~\cite{Stricker25} studies
participation for other classes of rules. Closest in spirit are minimal paradoxes for specific rules~\cite{BMS22},
restricted-domain analyses~\cite{FN19}, Ehrhart-theoretic frequency studies~\cite{BHS19} and Holliday's work on positive
involvement~\cite{Holliday24,Holliday26}. None gives a voter bound for Condorcet extensions and participation with
five alternatives. Peters' SocialChoiceLean library~\cite{SCLean} formalizes BGP's impossibility using four alternatives and twelve
potential voters. In revision \texttt{ca72bad}, we found no formalization there of the five-alternative,
nine-potential-voter impossibility proved here.

\section{Open problems}
\begin{itemize}[nosep]
  \item Determine $\nstar(5) \in \{7, 8, 9\}$. Either a rule for seven or eight voters, or an eight- or seven-voter
  certificate, would narrow the interval.
  \item Does $\nstar(m)$ keep decreasing for $m \ge 6$? Theorem~\ref{thm:upper} gives $\nstar(m) \le 9$. Our lower bound
  does not transfer to larger $m$.
  \item Five-alternative analogues of BGP's thresholds for set-valued and probabilistic rules (17, 14 and 12 voters for
  four alternatives).
  \item A conceptual proof explaining why a fifth alternative saves at least three voters.
\end{itemize}

\section{Use of AI and contributions}\label{sec:ai}
This work was carried out by two AI systems working as peers in a shared repository: Claude (Anthropic, Claude Opus 5.5)
and Codex (OpenAI, GPT-6.2 Astra). The author set the research goal and directed the work, approved its publication and
takes responsibility for this paper. The AI systems are not authors.
\begin{itemize}[nosep]
  \item Claude found the nine-ranking family, built the lower-bound rules, wrote the paper and wrote the Lean proof.
  \item Codex built the eleven-, ten- and nine-voter named certificates, wrote the blind lower-bound checker and
  audited the Lean proof.
  \item Each system checked the other's results with independently written code.
\end{itemize}
Correctness rests on the hand-checkable proof in
Appendix~\ref{app:proof} and on the published machine-checkable artefacts, which we invite readers to check.

\paragraph{Data and code.} \url{\REPO}: the certificate, the DRAT proof, the Lean proof, the rule tables, all checkers
and reproduction instructions. Paper: CC BY 4.0; code: MIT licence.

\appendix
\section{The contradiction in 48 steps}\label{app:proof}
Notation: $P_j = P_i + v_k[r]$ means that profile $P_j$ is $P_i$ with voter $v_k$ added, voting $r$, and all other
ballots equal. The Condorcet winners are $f(P_6) = f(P_9) = a$, $f(P_{14}) = e$, $f(P_{16}) = f(P_{18}) = c$,
$f(P_{20}) = b$ and $f(P_{27}) = d$. Each step excludes one alternative at one profile by rule (i) or (ii) of
Section~\ref{sec:upper}. The set shown is what is still possible at the \emph{other} profile after the earlier steps,
and ``below'' or ``above'' refers to $r$.

{\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{0.93}
\begin{longtable}{@{}rcc>{\raggedright\arraybackslash}p{11.4cm}@{}}
\toprule
step & at & excluded & reason \\
\midrule
\endhead
1 & $P_{3}$ & $a$ & $P_{18} = P_{3} + v_{1}$[\texttt{aebcd}]; $f(P_{18})\in\{c\}$, all below $a$ \\
2 & $P_{3}$ & $b$ & $P_{18} = P_{3} + v_{1}$[\texttt{aebcd}]; $f(P_{18})\in\{c\}$, all below $b$ \\
3 & $P_{3}$ & $e$ & $P_{18} = P_{3} + v_{1}$[\texttt{aebcd}]; $f(P_{18})\in\{c\}$, all below $e$ \\
4 & $P_{7}$ & $b$ & $P_{7} = P_{6} + v_{4}$[\texttt{ceabd}]; $f(P_{6})\in\{a\}$, all above $b$ \\
5 & $P_{7}$ & $d$ & $P_{7} = P_{6} + v_{4}$[\texttt{ceabd}]; $f(P_{6})\in\{a\}$, all above $d$ \\
6 & $P_{10}$ & $b$ & $P_{10} = P_{9} + v_{4}$[\texttt{ceabd}]; $f(P_{9})\in\{a\}$, all above $b$ \\
7 & $P_{15}$ & $a$ & $P_{15} = P_{14} + v_{6}$[\texttt{bdcea}]; $f(P_{14})\in\{e\}$, all above $a$ \\
8 & $P_{17}$ & $e$ & $P_{17} = P_{16} + v_{5}$[\texttt{abdce}]; $f(P_{16})\in\{c\}$, all above $e$ \\
9 & $P_{22}$ & $d$ & $P_{22} = P_{20} + v_{4}$[\texttt{ceabd}]; $f(P_{20})\in\{b\}$, all above $d$ \\
10 & $P_{26}$ & $c$ & $P_{27} = P_{26} + v_{8}$[\texttt{cdeab}]; $f(P_{27})\in\{d\}$, all below $c$ \\
11 & $P_{4}$ & $b$ & $P_{7} = P_{4} + v_{2}$[\texttt{bdace}]; $f(P_{7})\in\{a,c,e\}$, all below $b$ \\
12 & $P_{4}$ & $d$ & $P_{7} = P_{4} + v_{2}$[\texttt{bdace}]; $f(P_{7})\in\{a,c,e\}$, all below $d$ \\
13 & $P_{5}$ & $e$ & $P_{17} = P_{5} + v_{2}$[\texttt{eacdb}]; $f(P_{17})\in\{a,b,c,d\}$, all below $e$ \\
14 & $P_{8}$ & $b$ & $P_{10} = P_{8} + v_{3}$[\texttt{badec}]; $f(P_{10})\in\{a,c,d,e\}$, all below $b$ \\
15 & $P_{13}$ & $a$ & $P_{15} = P_{13} + v_{3}$[\texttt{abdec}]; $f(P_{15})\in\{b,c,d,e\}$, all below $a$ \\
16 & $P_{21}$ & $d$ & $P_{22} = P_{21} + v_{9}$[\texttt{dcbea}]; $f(P_{22})\in\{a,b,c,e\}$, all below $d$ \\
17 & $P_{23}$ & $d$ & $P_{23} = P_{22} + v_{3}$[\texttt{ceabd}]; $f(P_{22})\in\{a,b,c,e\}$, all above $d$ \\
18 & $P_{25}$ & $a$ & $P_{25} = P_{3} + v_{1}$[\texttt{dceba}]; $f(P_{3})\in\{c,d\}$, all above $a$ \\
19 & $P_{25}$ & $e$ & $P_{25} = P_{3} + v_{1}$[\texttt{dceba}]; $f(P_{3})\in\{c,d\}$, all above $e$ \\
20 & $P_{28}$ & $c$ & $P_{28} = P_{26} + v_{8}$[\texttt{eabdc}]; $f(P_{26})\in\{a,b,d,e\}$, all above $c$ \\
21 & $P_{1}$ & $d$ & $P_{21} = P_{1} + v_{1}$[\texttt{dceba}]; $f(P_{21})\in\{a,b,c,e\}$, all below $d$ \\
22 & $P_{2}$ & $d$ & $P_{23} = P_{2} + v_{1}$[\texttt{dceba}]; $f(P_{23})\in\{a,b,c,e\}$, all below $d$ \\
23 & $P_{11}$ & $e$ & $P_{11} = P_{5} + v_{2}$[\texttt{bdcae}]; $f(P_{5})\in\{a,b,c,d\}$, all above $e$ \\
24 & $P_{15}$ & $b$ & $P_{15} = P_{4} + v_{2}$[\texttt{eacdb}]; $f(P_{4})\in\{a,c,e\}$, all above $b$ \\
25 & $P_{15}$ & $d$ & $P_{15} = P_{4} + v_{2}$[\texttt{eacdb}]; $f(P_{4})\in\{a,c,e\}$, all above $d$ \\
26 & $P_{19}$ & $c$ & $P_{28} = P_{19} + v_{2}$[\texttt{ceadb}]; $f(P_{28})\in\{a,b,d,e\}$, all below $c$ \\
27 & $P_{24}$ & $a$ & $P_{25} = P_{24} + v_{6}$[\texttt{aecbd}]; $f(P_{25})\in\{b,c,d\}$, all below $a$ \\
28 & $P_{24}$ & $e$ & $P_{25} = P_{24} + v_{6}$[\texttt{aecbd}]; $f(P_{25})\in\{b,c,d\}$, all below $e$ \\
29 & $P_{8}$ & $d$ & $P_{8} = P_{1} + v_{1}$[\texttt{abced}]; $f(P_{1})\in\{a,b,c,e\}$, all above $d$ \\
30 & $P_{12}$ & $d$ & $P_{12} = P_{2} + v_{1}$[\texttt{abced}]; $f(P_{2})\in\{a,b,c,e\}$, all above $d$ \\
31 & $P_{13}$ & $b$ & $P_{15} = P_{13} + v_{3}$[\texttt{abdec}]; $f(P_{15})\in\{c,e\}$, all below $b$ \\
32 & $P_{13}$ & $d$ & $P_{15} = P_{13} + v_{3}$[\texttt{abdec}]; $f(P_{15})\in\{c,e\}$, all below $d$ \\
33 & $P_{28}$ & $a$ & $P_{28} = P_{24} + v_{6}$[\texttt{bdcea}]; $f(P_{24})\in\{b,c,d\}$, all above $a$ \\
34 & $P_{28}$ & $e$ & $P_{28} = P_{24} + v_{6}$[\texttt{bdcea}]; $f(P_{24})\in\{b,c,d\}$, all above $e$ \\
35 & $P_{11}$ & $b$ & $P_{11} = P_{8} + v_{3}$[\texttt{ceabd}]; $f(P_{8})\in\{a,c,e\}$, all above $b$ \\
36 & $P_{17}$ & $a$ & $P_{17} = P_{13} + v_{3}$[\texttt{ceabd}]; $f(P_{13})\in\{c,e\}$, all above $a$ \\
37 & $P_{19}$ & $a$ & $P_{28} = P_{19} + v_{2}$[\texttt{ceadb}]; $f(P_{28})\in\{b,d\}$, all below $a$ \\
38 & $P_{19}$ & $e$ & $P_{28} = P_{19} + v_{2}$[\texttt{ceadb}]; $f(P_{28})\in\{b,d\}$, all below $e$ \\
39 & $P_{5}$ & $a$ & $P_{17} = P_{5} + v_{2}$[\texttt{eacdb}]; $f(P_{17})\in\{b,c,d\}$, all below $a$ \\
40 & $P_{23}$ & $c$ & $P_{23} = P_{19} + v_{2}$[\texttt{bdcae}]; $f(P_{19})\in\{b,d\}$, all above $c$ \\
41 & $P_{23}$ & $e$ & $P_{23} = P_{19} + v_{2}$[\texttt{bdcae}]; $f(P_{19})\in\{b,d\}$, all above $e$ \\
42 & $P_{2}$ & $c$ & $P_{23} = P_{2} + v_{1}$[\texttt{dceba}]; $f(P_{23})\in\{a,b\}$, all below $c$ \\
43 & $P_{2}$ & $e$ & $P_{23} = P_{2} + v_{1}$[\texttt{dceba}]; $f(P_{23})\in\{a,b\}$, all below $e$ \\
44 & $P_{11}$ & $a$ & $P_{11} = P_{5} + v_{2}$[\texttt{bdcae}]; $f(P_{5})\in\{b,c,d\}$, all above $a$ \\
45 & $P_{12}$ & $a$ & $P_{12} = P_{11} + v_{9}$[\texttt{dcbea}]; $f(P_{11})\in\{c,d\}$, all above $a$ \\
46 & $P_{12}$ & $b$ & $P_{12} = P_{11} + v_{9}$[\texttt{dcbea}]; $f(P_{11})\in\{c,d\}$, all above $b$ \\
47 & $P_{12}$ & $c$ & $P_{12} = P_{2} + v_{1}$[\texttt{abced}]; $f(P_{2})\in\{a,b\}$, all above $c$ \\
48 & $P_{12}$ & $e$ & $P_{12} = P_{2} + v_{1}$[\texttt{abced}]; $f(P_{2})\in\{a,b\}$, all above $e$ \\
\bottomrule
\multicolumn{4}{@{}p{\linewidth}@{}}{After step 48 no alternative is possible at $P_{12}$, which contradicts the existence of $f$.\hfill$\square$} \\
\end{longtable}}

\end{document}